\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=28mm,top=25mm,bottom=27mm]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,65,93}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Quadratic recovery of exponential limits from a singular Landen iteration},pdfauthor={Etsuo Kato}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\title{\LARGE\bfseries Quadratic recovery of exponential limits\\from a singular Landen iteration}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study a descending Landen iteration in which selecting the smaller of two positive roots at every step sends both state variables to zero. A quotient of their powers retains a combination of complete and incomplete elliptic integrals up to an alternating sign in logarithmic coordinates. Using arithmetic and square roots, we recover a positive exponential limit $X$ with exact quadratic error constant $1/(8X)$, obtaining $e^{\pi/2}$ at the self-complementary midpoint. For any periodic word containing a small step, a rational periodic orbit determines the vanishing exponents. Our finite product correction gives the same quadratic error constant $3/(4PX)$ at every phase, where $P$ is a multiple of six clearing the phase denominators. We determine the least product length giving the prescribed leading term and prove a sharp remainder estimate.
\end{abstract}

\section{The iteration and the main result}\label{sec:1}

For $0<k<1$ write $k_c=\sqrt{1-k^2}$. We use the modulus convention and set
\[
K(k)=\int_0^{\pi/2}\frac{d\varphi}{\sqrt{1-k^2\sin^2\varphi}},
\qquad M(k)=\frac{\pi}{2K(k)},\qquad
H(k,t)=\int_0^t\frac{dx}{\sqrt{(1+x^2)(1+k^2x^2)}}.
\]
Thus $H(k,\infty)=K(k_c)$ by $x=\tan\varphi$. On the domain
\[
\mathcal D=\{(k,\nu):0<k<1,\ k^2<\nu<1\}
\]
put
\begin{equation}\label{eq:1}
t=\sqrt{\frac{1-\nu}{\nu-k^2}},\qquad
B=M(k)H(k,t),\qquad L=M(k)K(k_c).
\end{equation}
Here $L=L(k)$ depends only on the modulus. Solving \eqref{eq:1} for $\nu$ gives
\[
\nu=N_k(t)=\frac{1+k^2t^2}{1+t^2}.
\]
Since $N_k'(t)=-2t(1-k^2)/(1+t^2)^2$ and the endpoint values are $1,k^2$, this is a decreasing bijection from $(0,\infty)$ onto $(k^2,1)$.

These analytic quantities identify the limit. All steps of the algorithm below are algebraic.

Given $(k,\nu)$, compute
\begin{equation}\label{eq:2}
h=\left(\frac{k}{1+k_c}\right)^2,\qquad
p=(1+h)^2\nu-2h,\qquad
a=\frac{p+\sqrt{p^2-4h^2}}2,\qquad b=\frac{h^2}{a}.
\end{equation}
The next pair is $(h,a)$ for a large step and $(h,b)$ for a small step. The formula for $h$ is the classical descending Landen transformation~\cite[\S\,19.8(ii)]{DLMFLanden}. One way to see why two roots arise is to substitute $x=(1+h)y/(1-hy^2)$ in the factor $1+\nu x^2$ of the third-kind integral~$\Pi(\varphi,1-\nu,k_c)$. Indeed, for characteristic $1-\nu$ the Legendre denominator $1-(1-\nu)\sin^2\varphi$ equals $(1+\nu x^2)/(1+x^2)$ in tangent coordinates. Clearing the denominator in $1+\nu x^2$ gives
\[
(1-hy^2)^2+\nu(1+h)^2y^2=(1+ay^2)(1+by^2).
\]
This factorization also inverts the characteristic transformation in~\cite[(19.8.14)--(19.8.15)]{DLMFLanden}. Apply that descending formula at modulus $h_c=\sqrt{1-h^2}$, whose descendant is $k_c$. For either $z=a$ or $z=b$, the characteristic $1-z$ transforms to
\[
\frac{(1-z)(z-h^2)}{z(1+h)^2}
=1-\frac{(z+h)^2}{z(1+h)^2}=1-\nu,
\]
where the last equality uses $z+h^2/z=p$. Only first-kind integrals will be needed in the proofs.

\begin{theorem}[Repeated small steps]\label{th:1.1}
Start at any point of $\mathcal D$ and always select $b$. Define
\[
X=\exp(4L_0-6B_0),\quad
R_n=\frac{4\nu_n^3}{k_n^4},\quad w_n=\frac{k_n^2}{\nu_n},\quad
f(w)=\left(\frac{2}{1+\sqrt{1-w}}\right)^6 .
\]
Then $(k_n,\nu_n)\to(0,0)$, $\nu_n\asymp k_n^{4/3}$, and $R_n^{(-1)^n}\to X$. Let $a_n$ denote the larger root computed by \eqref{eq:2} at the current state, even though the smaller root is selected. The corrected output
\begin{equation}\label{eq:3}
X_n=\left(R_n\frac{f(a_n)}{f(w_n)}\right)^{(-1)^n}
\end{equation}
satisfies
\begin{equation}\label{eq:4}
\log(X_n/X)=(-1)^{n+1}\frac{k_n^2}{2}+O(k_n^{8/3}),
\qquad
\lim_{n\to\infty}\frac{|X_{n+1}-X|}{|X_n-X|^2}
=\frac1{8X}.
\end{equation}
For $k_0=\nu_0=1/\sqrt2$ the limit is $e^{\pi/2}$.
\end{theorem}

The two continuous coordinates tend to the same point for every input. The quotient in \eqref{eq:3} is undefined at that point. A sign coordinate $\sigma_0=1$, $\sigma_{n+1}=-\sigma_n$ implements the alternating exponent by $(1+\sigma)U/2+(1-\sigma)/(2U)$ for a positive base $U$. Each update and output uses a fixed number of real arithmetic operations and positive square roots, independent of $n$. Thus algebraic inputs give algebraic approximants. We do not claim minimal state dimension or a bound on bit complexity.

\paragraph{Relation to classical algorithms.}
The Grötzsch ring function $\mu(k)$~\cite{Anderson} is precisely $L(k)$, and the elliptic nome is $q(k)=\exp(-2L(k))$~\cite[(22.2.1)]{DLMFNome}. Thus $X=q(k_0)^{-2}\exp(-6B_0)$. The approximation of $K(k_c)$ by $\log(4/k)$ for small $k$ also underlies logarithm algorithms based on the arithmetic-geometric mean (AGM)~\cite{BrentSlides,Brent}. Here the difficulty is that the incomplete integral grows along with the complete one. The leading terms cancel in $4L_n-6B_n$, leaving a bounded quantity whose sign reverses at each small step.

For comparison, $q(k_n)=q(k_0)^{2^n}$ by \eqref{eq:6}, so Lemma~\ref{th:3.1} gives $q(k_0)=\lim_{n\to\infty}(k_n/4)^{2^{1-n}}$. This extraction uses roots of increasing order. Starting at the same self-complementary midpoint and taking only large steps, the output of Proposition~\ref{th:2.3} tends to $e^{\pi/4}$, so its square has the same limit as \eqref{eq:3}. Our aim is to recover $X$ from the two vanishing coordinates with a fixed formula, including the contribution of the initial endpoint.

Root choices also occur in the complex AGM, where an eventually correct choice of square-root signs characterizes a nonzero limit for nondegenerate initial pairs~\cite{Cox,CoxSlides}. In \eqref{eq:2} both roots are positive and the modulus follows the same trajectory for either choice. The choice acts on the endpoint, and the information recovered here survives even when the pair converges to zero. Section~\ref{sec:5} extends this construction to periodic choices.

\paragraph{Comparison with scalar iteration.}
The minimum state dimension in~\cite[\S\,2]{Dimension} and the square-root costs in~\cite[\S\,1]{Costs} concern exact reproduction of a tail generated by a scalar analytic germ. For \eqref{eq:3}, even a scalar $C^2$ germ cannot generate the output tail. Indeed, \eqref{eq:4} makes $X_n-X$ eventually nonzero and, since $k_{n+1}\sim k_n^2/4$, gives
\[
\frac{X_{n+1}-X}{(X_n-X)^2}=\frac{(-1)^n}{8X}+o(1).
\]
If $X_{n+1}=T(X_n)$ eventually for a $C^2$ germ at $X$, continuity would give $T(X)=X$ and quadratic convergence would force $T'(X)=0$. Taylor's formula would then give a limit of $T''(X)/2$ for this quotient, a contradiction. This argument concerns the output itself and gives no lower bound on the number of auxiliary coordinates in a semialgebraic realization.

\section{Endpoint transport}\label{sec:2}

\begin{lemma}[Descent and inversion]\label{th:2.1}
Define
\[
F_k(t)=\frac{2t}{1+h+\sqrt{(1+h)^2+4ht^2}} .
\]
For $t>0$ and $u=F_k(t)$ one has $0<u<1/\sqrt h$ and
\begin{equation}\label{eq:5}
H(k,t)=(1+h)H(h,u),\qquad M(h)=(1+h)M(k),
\end{equation}
\begin{equation}\label{eq:6}
H(k,1/(kt))=K(k_c)-H(k,t),\qquad L(h)=2L(k).
\end{equation}
\end{lemma}

\begin{proof}
The inverse endpoint formula is $t=(1+h)u/(1-hu^2)$. Since $k^2=4h/(1+h)^2$, substitution in $H$ uses
\[
1+t^2=\frac{(1+u^2)(1+h^2u^2)}{(1-hu^2)^2},
\quad
1+k^2t^2=\frac{(1+hu^2)^2}{(1-hu^2)^2}.
\]
The derivative is $(1+h)(1+hu^2)/(1-hu^2)^2$. This proves the first identity. For the second, the substitution $\sin\varphi=(1+h)y/(1+hy^2)$, $0\le y\le1$, gives $K(k)=(1+h)K(h)$. Indeed the new sine increases from zero to one with derivative $(1+h)(1-hy^2)/(1+hy^2)^2>0$, and $1-k^2\sin^2\varphi=(1-hy^2)^2/(1+hy^2)^2$ and $\cos^2\varphi=(1-y^2)(1-h^2y^2)/(1+hy^2)^2$.

Inversion $x\mapsto1/(kx)$ preserves the positive integration element with reversed orientation. In particular $H(h,1/\sqrt h)=K(\sqrt{1-h^2})/2$. Letting $t\to\infty$ in \eqref{eq:5} gives \eqref{eq:6}.
\end{proof}

\begin{lemma}[Choice of root]\label{th:2.2}
Both steps preserve $\mathcal D$. With $\epsilon=1$ for a large step and $\epsilon=-1$ for a small step one has
\begin{equation}\label{eq:7}
L_{\rm next}=2L,\qquad B_{\rm next}=\epsilon B+(1-\epsilon)L .
\end{equation}
\end{lemma}

\begin{proof}
The bounds on $\nu$ imply $2h<p<1+h^2$. The roots of $z^2-pz+h^2$ therefore satisfy $h^2<b<h<a<1$, by testing at $0,h,1$ and using their product. Substitution of the inverse endpoint formula gives
\[
N_k(t)=\frac{(1+hu^2)^2}{(1+u^2)(1+h^2u^2)}
       =\frac{(N_h(u)+h)^2}{(1+h)^2N_h(u)} .
\]
As $u<1/\sqrt h$, one has $N_h(u)>h$. Hence $a=N_h(u)$ and $b=N_h(1/(hu))$. Since $0<u<1/\sqrt h<1/(hu)$, bijectivity of $N_h$ shows that the new endpoints are $u$ and $1/(hu)$, respectively. Equations \eqref{eq:5} and \eqref{eq:6} now give \eqref{eq:7}.
\end{proof}

\paragraph{Amplitude interpretation.}
For $\varphi=\arctan t$ we have $H(k,t)=F(\varphi,k_c)$. Descent in $k$ gives ascent in $k_c$, since $h_c=2\sqrt{k_c}/(1+k_c)$. With $\psi=\arctan u$, the inverse endpoint formula gives $\sin(2\psi-\varphi)=k_c\sin\varphi$. In tangent coordinates the sine identity reads $2u-(1-u^2)t=k_ct(1+u^2)$. Using $k_c=(1-h)/(1+h)$ reduces it to $t(1-hu^2)=(1+h)u$. Since $0<\psi<\varphi<\pi/2$, we have $-\pi/2<2\psi-\varphi<\pi/2$. Thus $2\psi-\varphi=\arcsin(k_c\sin\varphi)$ on the principal branch of~\cite[(19.8.16)--(19.8.17)]{DLMFLanden}. The other amplitude $\psi'=\pi/2+\varphi-\psi$ has $\tan\psi'=-1/(hu)$ by the tangent subtraction formula. Reflection to $\pi-\psi'$ gives the small-step endpoint.

\paragraph{Integral estimate.}
For every $u>0$,
\[
0\le\operatorname{arsinh}u-H(k,u)
\le \tfrac12 k^2\int_0^u\frac{x^2\,dx}{\sqrt{1+x^2}}
\le k^2u^2/4 .
\]
This follows from $1-(1+s)^{-1/2}\le s/2$ for $s\ge0$ and $x^2/\sqrt{1+x^2}\le x$ for $x\ge0$. In particular the convergence to $\operatorname{arsinh}u$ is uniform on bounded endpoint intervals.

\begin{proposition}[The regular endpoint]\label{th:2.3}
Under large steps alone $t_n$ decreases to $S=\sinh B_0>0$, and
\[
t_n-S\sim \tfrac14 S(1+S^2)k_n^2.
\]
Consequently $t_n+\sqrt{1+t_n^2}$ converges quadratically to $\exp B_0$.
\end{proposition}

\begin{proof}
The continuous modulus map satisfies $0<h<k$ on $(0,1)$, so its decreasing orbit has limit zero for every choice of roots. Also $k_{n+1}\sim k_n^2/4$. For large steps $t_n=(1+h)u/(1-hu^2)>u=t_{n+1}$, with $h=k_{n+1}$. Write $S$ for the limit. The preceding integral estimate, together with $M(k)\to1$, gives $B_0=B_n\to\operatorname{arsinh}S$, so $S=\sinh B_0>0$. Exactly,
\[
t_n-t_{n+1}=\frac{h\,t_{n+1}(1+t_{n+1}^2)}{1-ht_{n+1}^2}.
\]
The sum starting at the next step is $O(k_n^4)$ since the moduli eventually decrease at least geometrically. The output has positive derivative at $S$.
\end{proof}

\section{Moving endpoints and the uncorrected limit}\label{sec:3}

\begin{lemma}[Uniform interior estimate]\label{th:3.1}
Suppose $k\to0$ along a sequence in $\mathcal D$ with $B/L$ in a compact subinterval of $(0,1)$. Write
\[
\widehat L=\log(4/k),\qquad \widehat B=\tfrac12\log(4/\nu).
\]
Then $L-\widehat L=o(1)$ and $B-\widehat B=o(1)$. More precisely, if $B=\theta L+O(1)$ for $\theta$ ranging over a finite subset of $(0,1)$, then
\begin{equation}\label{eq:8}
\nu\asymp k^{2\theta},\qquad
B-\widehat B=O(k^{2\min(\theta,1-\theta)}),\qquad L-\widehat L=-k^2/4+O(k^4).
\end{equation}
\end{lemma}

\begin{proof}
We have $M(k)=1+O(k^2)$ directly from the integral for $K$. Apply the integral estimate of Section~\ref{sec:2} at $u=1/\sqrt k$ and double by inversion. Since $\operatorname{arsinh}u=\log(2u)+O(u^{-2})$ as $u\to\infty$, we obtain $K(k_c)=\log(4/k)+O(k)$ and hence $\Delta(k):=L(k)-\widehat L(k)=O(k)$. To sharpen this estimate, use \eqref{eq:6} and $k^2=4h/(1+h)^2$ to write
\[
\Delta(k)=\tfrac12 \Delta(h)-\log(1+h).
\]
Since $h=k^2/4+O(k^4)$, the first application gives $\Delta(k)=O(k^2)$. Applying the same identity again gives $\Delta(h)=O(h^2)$ on the right-hand side and hence the expansion in \eqref{eq:8}. In fact $h=k^2/4+k^4/8+O(k^6)$, so one further substitution gives
\[
\Delta(k)=-h+\tfrac38 h^2+O(h^3)
=-\tfrac14 k^2-\tfrac{13}{128}k^4+O(k^6).
\]
Both $B$ and $L-B$ diverge. The bounds $B\le\operatorname{arsinh}t$ and $L-B\le\operatorname{arsinh}(1/(kt))$ imply $t\to\infty$ and $kt\to0$. Thus
\[
B=\log(2t)+O(t^{-2}+k^2t^2+k^2\log(1/k)).
\]
The exact difference $\widehat B-\log(2t)$ equals $\tfrac12\log((1+t^{-2})/(1+k^2t^2))$. This gives both small remainders. Under the extra hypothesis, $\log(2t)=\theta\log(4/k)+O(1)$ and $t\asymp k^{-\theta}$. Substitution yields \eqref{eq:8}.
\end{proof}

\begin{proof}[Proof of the limit in Theorem~\ref{th:1.1}]
Equation \eqref{eq:7} gives
\[
L_n=2^nL_0,\qquad B_n=\tfrac23 L_n+(-1)^n(B_0-\tfrac23 L_0).
\]
Lemma~\ref{th:3.1} applies eventually with $\theta=2/3$. Since $\log R_n=4\widehat L_n-6\widehat B_n$, it proves the limit and the assertion on $\nu_n$. At the stated self-complementary input $t_0=1/\sqrt{k_0}$, inversion gives $B_0=L_0/2$ and $L_0=\pi/2$. Thus $X=e^{\pi/2}$.
\end{proof}

\section{Cancellation and the quadratic error constant}\label{sec:4}

\begin{proof}[Completion of the proof of Theorem~\ref{th:1.1}]
The root equation implies
\[
\nu=\frac{(a+h)^2}{a(1+h)^2},\quad
w=\frac{4ha}{(a+h)^2},\quad f(w)=(1+h/a)^6 .
\]
The last identity uses $a>h$. For a small step $w_{n+1}=a_n$, and substituting $\nu_{n+1}=h^2/a$ gives
\[
R_n=\frac{(a+h)^6}{4a^3h^2(1+h)^2},\qquad R_{n+1}=\frac{4h^2}{a^3}.
\]
Multiplication yields
\begin{equation}\label{eq:9}
R_n R_{n+1}=\frac{f(w_n)}{(1+k_{n+1})^2}.
\end{equation}
Set $U_n=R_n f(w_{n+1})/f(w_n)$. By \eqref{eq:8}, $w_n=O(k_n^{2/3})$, so $X_n=U_n^{(-1)^n}\to X$. Equation \eqref{eq:9} simplifies to
\[
\log(X_n/X_{n+1})=(-1)^n
\left(\log f(w_{n+2})-2\log(1+k_{n+1})\right).
\]
Now $w_{n+2}=O(k_n^{8/3})$, $\log f(w)=O(w)$ at zero, and $k_{n+1}=k_n^2/4+O(k_n^4)$. Summing the logarithmic differences from $n$ to infinity adds a tail of size $O(k_n^4)$ beyond the first term. This proves the expansion in \eqref{eq:4}. The absolute error is asymptotic to $X k_n^2/2$, which yields the stated constant.
\end{proof}

\section{Periodic choices of roots}\label{sec:5}

Fix a word of length $m$ containing at least one small step and repeat it indefinitely, starting at position zero. Let $\epsilon_n$ be the corresponding signs as in \eqref{eq:7}. Define $\sigma_0=1$ and $\sigma_{n+1}=\epsilon_n\sigma_n$.

\begin{proposition}[Periodic phases]\label{th:5.1}
There is a unique $m$-periodic sequence of rational numbers $\theta_n\in(0,1)$ satisfying
\begin{equation}\label{eq:10}
\theta_{n+1}=\frac{1-\epsilon_n+\epsilon_n\theta_n}{2}.
\end{equation}
If $D_0=B_0-\theta_0 L_0$, then $B_n=\theta_n L_n+\sigma_n D_0$ and $\nu_n\asymp k_n^{2\theta_n}$. In particular, along phase $i$ the limit of $\log\nu_n/\log k_n$ is $2\theta_i$.
\end{proposition}

\begin{proof}
The maps $y\mapsto y/2$ and $y\mapsto1-y/2$ preserve $[0,1]$. Their composition over the word has rational coefficients and slope $\pm2^{-m}$, hence a unique rational fixed point. An input zero becomes strictly positive after the first small step and remains so. Applying this argument to each cyclic rotation excludes zero at every phase. A phase equal to one would require a preceding zero. Subtraction of \eqref{eq:10} times $L_{n+1}$ from \eqref{eq:7} gives the identity for $B_n$. Apply Lemma~\ref{th:3.1} using finiteness of the phases.
\end{proof}

\begin{theorem}[One-step recovery for periodic words]\label{th:5.2}
Choose a positive multiple $P$ of six for which every $P\theta_i$ is an integer. Put
\[
\delta=\min_{0\le i<m}2\min(\theta_i,1-\theta_i),\quad
X=\exp(-P D_0).
\]
Choose an integer $J\ge1$ such that $2^J\delta>2$ and set $\rho=\min\{2^J\delta,4\}$. Compute $a_{n+j},h_{n+j}$ by \eqref{eq:2} at each prescribed state for $0\le j<J$, including positions where $b_{n+j}$ is selected. Define
\begin{equation}\label{eq:11}
\begin{aligned} V_n&=
(4/\nu_n)^{-P/2}(4/k_n)^{P\theta_n}
(1+h_n)^{P(2/3-\theta_n)}
\\[-2pt]&\quad{}\times\prod_{j=0}^{J-1}
(1+h_{n+j}/a_{n+j})^{-P\sigma_n\sigma_{n+j}},
\qquad Y_n=V_n^{\sigma_n}.
\end{aligned}
\end{equation}
Then
\begin{equation}\label{eq:12}
\log(Y_n/X)=-\frac{P\sigma_n}{12}k_n^2+O(k_n^\rho),
\qquad
\lim_{n\to\infty}\frac{|Y_{n+1}-X|}{|Y_n-X|^2}=\frac{3}{4PX}.
\end{equation}
The implied constant may depend on the initial pair, the word, $P$ and $J$, and is uniform over phases. All exponents in \eqref{eq:11} are integers fixed by the phase and sign. The number of arithmetic operations and square roots per output is bounded independently of $n$.
\end{theorem}

\begin{proof}
To track the defect of elementary logarithms put
\[
d_n=\widehat B_n-\theta_n\widehat L_n,\qquad
c_n=\log(1+h_n/a_n),\qquad l_n=\log(1+h_n).
\]
Writing $\widehat B_{a,n}=\frac12\log(4/a_n)$, the equations of Section~\ref{sec:4} give exactly
\[
\widehat L_n=\tfrac12\widehat L_{n+1}+l_n,\qquad
\widehat B_n=\widehat B_{a,n}-c_n+l_n.
\]
At the next state $\widehat B_{n+1}$ equals $\widehat B_{a,n}$ for the large root and $\widehat L_{n+1}-\widehat B_{a,n}$ for the small root, since $a_nb_n=h_n^2$. Inserting \eqref{eq:10} gives
\begin{equation}\label{eq:13}
d_n-\epsilon_n d_{n+1}=-c_n+(1-\theta_n)l_n.
\end{equation}
Iterate \eqref{eq:13} and move the $c$ terms to the left. Add $(\theta_n-2/3)l_n$ to both sides. Since $\prod_{r=0}^{j-1}\epsilon_{n+r}=\sigma_n\sigma_{n+j}$, we obtain
\[
\begin{aligned}
d_n+\sum_{j=0}^{J-1}\sigma_n\sigma_{n+j}c_{n+j}
  +(\theta_n-2/3)l_n
&=\sigma_n\sigma_{n+J}d_{n+J}+\tfrac13 l_n\\
&\quad+\sum_{j=1}^{J-1}\sigma_n\sigma_{n+j}
(1-\theta_{n+j})l_{n+j}.
\end{aligned}
\]
The left side times $-P\sigma_n$ is $\log Y_n$. By \eqref{eq:8},
$d_{n+J}=\sigma_{n+J}D_0+O(k_{n+J}^{\delta})$. As $J$ is fixed, $k_{n+J}=O(k_n^{2^J})$, so the defect contributes $O(k_n^{2^J\delta})$. The sum on the right is $O(k_n^4)$ while $l_n=k_n^2/4+O(k_n^4)$. This proves the first assertion of \eqref{eq:12}. The absolute error is asymptotic to $PX k_n^2/12$. Using $k_{n+1}\sim k_n^2/4$ proves the second.

The exponents are integers because $6\mid P$ and $P\theta_i\in\mathbb Z$. For each of at most $2m$ phase and sign combinations, \eqref{eq:11} uses $J$ evaluations of \eqref{eq:2} and a fixed list of integer powers and arithmetic operations. All divisors are positive. Taking the maximum of these finite operation counts gives the asserted bound.
\end{proof}

\paragraph{Implementation remark.}
With phase and sign supplied by a finite controller, one can evaluate \eqref{eq:11} on a temporary copy and retain just the first successor for the next update. Alternatively, allow auxiliary real coordinates initialized to a unit vector of length $2m$. Rotate this vector by one position per step. Both phase and sign repeat after $2m$ steps, so weighting the $2m$ candidate outputs and successors by the vector entries selects the prescribed pair of formulas. Every candidate is defined throughout $\mathcal D$ by Lemma~\ref{th:2.2}.

\paragraph{Why the phase correction appears.}
Without the factor $(1+h_n)^{P(2/3-\theta_n)}$, the coefficient $1/3$ in the proof would be $1-\theta_n$. The factor makes the leading absolute error independent of phase. We have chosen $1/3$ to recover the all-small formula exactly. We do not optimize $P$ or compare the cost of different correction formulas.

\paragraph{Reduction to Theorem~\ref{th:1.1}.}
For the all-small word one has $\theta=2/3$, $\delta=2/3$. Take $P=6$ and $J=2$. The first two factors of \eqref{eq:11} multiply to $R_n$. The phase correction is one and the two remaining factors multiply to $f(w_{n+1})/f(w_n)$. Equation \eqref{eq:12} gives $1/(8X)$.

\paragraph{Scalar iteration for periodic words.}
The same obstruction applies to every output of Theorem~\ref{th:5.2}. By \eqref{eq:12}, $Y_n-X=-(PX/12)\sigma_n k_n^2+o(k_n^2)$, so the errors are eventually nonzero and
\[
\frac{Y_{n+1}-X}{(Y_n-X)^2}
=-\frac{3\sigma_{n+1}}{4PX}+o(1).
\]
Every period contains a small step, which reverses the sign of $\sigma_n$. Both signs therefore occur infinitely often. The signed quotient thus has two distinct accumulation points, $\pm 3/(4PX)$. By the Taylor argument in ``Comparison with scalar iteration'' in Section~\ref{sec:1}, no scalar $C^2$ germ at $X$ can generate this output tail.

\begin{proposition}[Length of the correction in \eqref{eq:11}]\label{th:5.3}
Keep the word, initial pair and $P$ of Theorem~\ref{th:5.2}. Allow every integer $J\ge1$, including those for which $2^J\delta\le2$. Write $Y_n^{(J)}$ for the output in \eqref{eq:11} and define the remainder and exponent by
\[
r_n^{(J)}=\log(Y_n^{(J)}/X)+\frac{P\sigma_n}{12}k_n^2,
\qquad \beta=2^J\delta.
\]
For every such $J$ we have $Y_n^{(J)}\to X$. The stronger estimate $r_n^{(J)}=o(k_n^2)$ holds along the full sequence if and only if $\beta>2$. For $\beta>2$, the uniform remainder exponent $\rho$ in \eqref{eq:12} is sharp. For every $J\ge1$, including the case $\beta<2$, we have
\begin{equation}\label{eq:14}
0<\limsup_{n\to\infty}
\frac{|r_n^{(J)}|}{k_n^{\min(\beta,4)}}<\infty .
\end{equation}
\end{proposition}

\begin{proof}
Put $s=\min_i\theta_i$. A phase attaining $s$ must be followed by a small step, since a large step would give $s/2$. The next phase is therefore $1-s/2$. No small step can produce a larger value, and every large step produces a value below $1/2$. Consequently $\max_i\theta_i=1-s/2$ and $\delta=2\min(s,s/2)=s$. Each phase is the fixed point of a cyclic composition $y\mapsto(A\pm y)/2^m$ with integer $A$. Its reduced denominator divides $2^m\mp1$ and exceeds one since the phase lies in $(0,1)$. Multiplication by $2^J$ preserves this odd denominator of $s$, so $\beta$ is not an integer. In particular $\beta\ne2,4$.

First suppose $\beta>4$. Here $J\ge3$. In the identity following \eqref{eq:13} the terminal error is $o(k_n^4)$, and all terms with $j\ge2$ are $O(k_n^8)$. Expanding $l_n=k_n^2/4+3k_n^4/32+O(k_n^6)$ and $l_{n+1}=k_n^4/64+O(k_n^6)$ yields
\[
r_n^{(J)}=-P\sigma_n\left(\frac1{32}
+\frac{\epsilon_n(1-\theta_{n+1})}{64}\right)k_n^4+o(k_n^4).
\]
The parenthesis exceeds $1/64$, proving \eqref{eq:14} in this case.

Now let $\beta<4$ and choose an integer $J'>J$ with $2^{J'}\delta>4$. Comparing the products in \eqref{eq:11} gives exactly
\[
r_n^{(J)}=r_n^{(J')}+P\sum_{j=J}^{J'-1}\sigma_{n+j}c_{n+j}.
\]
By Section~\ref{sec:4}, $6c_i=\log f(w_i)$ for either choice of root, where $w_i=k_i^2/\nu_i$. Since $\log f(w)=3w/2+O(w^2)$, Proposition~\ref{th:5.1} gives $c_i\sim w_i/4\asymp k_i^{2(1-\theta_i)}$. For each fixed $j$, we have $k_{n+j}\asymp k_n^{2^j}$ with comparison constants that may depend on $j$. Since $j$ ranges over the fixed finite set $J\le j<J'$, the following comparison holds uniformly over these indices.
\[
c_{n+j}\asymp k_n^{2^{j+1}(1-\theta_{n+j})}.
\]
The exponent is at least $2^js$. Thus $c_{n+J}=O(k_n^\beta)$, and every later summand is $O(k_n^{2\beta})$. Since $r_n^{(J')}=O(k_n^4)$ by the first case, we obtain
\[
r_n^{(J)}=P\sigma_{n+J}c_{n+J}+o(k_n^\beta).
\]
On the infinite subsequence where $\theta_{n+J}=1-s/2$, the exponent for $j=J$ equals $\beta$. The lower bound in $\asymp$ gives $c_{n+J}/k_n^\beta\ge C$ for some $C>0$ and all sufficiently large indices on this subsequence. Hence $|r_n^{(J)}|/k_n^\beta\ge PC/2$ there, proving \eqref{eq:14}.

As $\beta>0$, \eqref{eq:14} implies $r_n^{(J)}\to0$ and therefore $Y_n^{(J)}\to X$ for every $J$. For $\beta>2$ the remainder is $o(k_n^2)$. For $\beta<2$, on the subsequence just identified,
\[
\log(Y_n^{(J)}/X)=P\sigma_{n+J}c_{n+J}+o(k_n^\beta).
\]
Its magnitude is then of order $k_n^\beta$ and its eventual sign there is $\sigma_{n+J}$. This rules out the prescribed quadratic leading term along the full sequence and completes the proof.
\end{proof}

For example, two large steps followed by a small step give phases $(8/9,4/9,2/9)$. With $J=3$ the residual has magnitude comparable to $k_n^{16/9}$ when $n\equiv0\pmod 3$, overwhelming the quadratic term. With $J=4$ the sharp uniform exponent is $32/9$. This threshold counts factors in \eqref{eq:11}. Algebraic simplification can reduce the number of states evaluated, as \eqref{eq:3} illustrates.

\clearpage
\section{Examples and scope}\label{sec:6}

For alternating large and small steps, in that order, the phase map over a period is $y\mapsto1-y/4$. Thus $(\theta_0,\theta_1)=(4/5,2/5)$, and the two exponents of $\nu$ relative to $k$ are $8/5$ and $4/5$. We can take $P=30$ and $J=3$. At $k_0=\nu_0=1/2$, inversion gives $B_0=L_0/2$, so $X=\exp(9L_0)$.

The following absolute errors were computed with 240 decimal digits. The first column uses \eqref{eq:3} at the self-complementary input. The second uses \eqref{eq:11} for the alternating example. Row $n$ uses only state $n$ for \eqref{eq:3}, and states $n,n+1,n+2$ for \eqref{eq:11} with $J=3$. To reproduce the reference values, use $e^{\pi/2}$ and $\exp(9\pi K(\sqrt3/2)/(2K(1/2)))$. In software accepting the parameter instead of the modulus, pass the square of the argument to the complete integral.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ & Small steps & Alternating steps\\
\midrule
$0$ & $1.065821$ & $3.6575315\times 10^{7}$\\
$1$ & $6.0641512\times 10^{-2}$ & $9.1537582\times 10^{5}$\\
$2$ & $1.3329879\times 10^{-4}$ & $2.9837196\times 10^{2}$\\
$3$ & $4.6788688\times 10^{-10}$ & $3.1130074\times 10^{-5}$\\
$4$ & $5.6918899\times 10^{-21}$ & $3.3886464\times 10^{-19}$\\
$5$ & $8.4185024\times 10^{-43}$ & $4.0153041\times 10^{-47}$\\
$6$ & $1.8415839\times 10^{-86}$ & $5.6377112\times 10^{-103}$\\
\bottomrule
\end{tabular}
\end{center}

The predicted constants are approximately $0.02598494704$ and $3.4967609\times10^{-10}$. The table illustrates the asymptotics and carries no interval certification.

The all-large word has constant phase value $\theta_n=0$ and the regular limit of Proposition~\ref{th:2.3}. This exhausts periodic words. The proof of Theorem~\ref{th:5.2} uses a positive distance of the phases from both endpoints and a common denominator for all phases. For nonperiodic words these two requirements raise separate questions. It is also natural to ask which fixed algebraic outputs can recover limits without temporary forward steps.

Finally, \eqref{eq:3} tends to $e$ exactly when $4L_0-6B_0=1$. At the self-complementary modulus this requires $H(k_0,t_0)/K(k_0)=2/3-1/(3\pi)$. For algebraic input, $t_0$ is algebraic and $H(k_0,t_0)$ is an elliptic logarithm in the normalization $dx/y$ on $y^2=(1+x^2)(1+k_0^2x^2)$ with origin $(0,1)$. Thus the condition relates an elliptic logarithm to a complete integral and $\pi$. We leave the existence of such an algebraic input open.

\section*{AI disclosure}
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for mathematical exploration, proof development and verification, literature searches, drafting and revision. Codex was also used to prepare and check the \LaTeX{} source and PDF. Anthropic Claude Opus 5.5 provided AI review of successive drafts, including proof checks, literature suggestions, numerical comparisons and a review of the typesetting. Its suggestions included testing shorter corrections in~\eqref{eq:11} and extending the scalar iteration argument to periodic words. Numerical checks used Python with \texttt{mpmath}.

\end{document}